\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\TV}{\operatorname{TV}}
\title{A Sharp Photon-Number Distance Hierarchy\\ for Weakly Squeezed Light with Additive Noise}
\author{Lin Tao\\ \small Independent Researcher, Shanghai, China\\
\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\
\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\hypersetup{pdfauthor={Lin Tao}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A squeezed vacuum with parameter \(r\) receives circular displacement noise of mean photon number \(\alpha r\) and is phase twirled. We determine the leading total variation distance of its photon numbers to all Poisson mixtures of exactly the same mean. In each strict shifted-moment region, the first negative shifted Hankel form gives an odd exponent and an explicit coefficient, including \(215r^5/256+O(r^6)\) at \(\alpha=1/2\). The exponent becomes arbitrarily large as \(\alpha\) tends to one through strict regions. At the first singular proportion, \(\alpha_*=[(\sqrt{33}-5)/4]^{1/2}\), the window \(\alpha=\alpha_*+sr\) instead has a positive fourth-order coefficient, uniformly for bounded \(s\). We give its exact variational formula, which requires at most four fixed-intensity Poisson components, and two explicit branches. The singular proof accounts for possible loss of first moment in the scaled count limit while the physical competitors have exactly the prescribed mean at every \(r\).
\end{abstract}
\section{Count model and result}
Use \([Q,P]=i\) and vacuum covariance \(I_2/2\). Adding a circular coherent displacement of mean intensity \(\alpha r\) to the squeezed vacuum gives covariance
\(V_r=\tfrac12\operatorname{diag}(e^{2r},e^{-2r})+\alpha r I_2\); twirling leaves its count law \(p^{(r)}\) unchanged. Every positive Glauber--Sudarshan measure gives a mixed Poisson law
\(c_j=\int_0^\infty e^{-I} I^j/j!\,d\mu(I)\); every such measure is realized by randomizing the phase of coherent states with intensity \(I\). Require the exact mean \(\int I\,d\mu=\alpha r+\sinh^2 r\).
Write \(\mathcal D_\alpha(r)=\inf_c \TV(p^{(r)},c)\), with \(\TV(p,c)=\tfrac12\sum_j|p_j-c_j|\). This equals half the trace-norm distance of the twirled target to the same-mean classical states, since one may twirl any competitor without increasing distance or changing the mean or classicality.

Let \(G_+,G_-\) be independent gamma variables with shape \(1/2\) and unit scale, \(X_\alpha=(\alpha+1)G_++(\alpha-1)G_-\), \(m_j=\E X_\alpha^j\), and \(S_\ell=[m_{i+j+1}]_{0\le i,j<\ell}\).

\begin{theorem}\label{main}
Fix \(0<\alpha<1\). Suppose \(S_h>0\) and \(S_{h+1}\) has strictly negative Schur complement over \(S_h\), for some \(h\ge1\). Let \(u\) be the monic degree-\(h\) polynomial orthogonal to lower powers for the shifted pairing \(\E[X_\alpha f(X_\alpha)g(X_\alpha)]\). Set \(n=2h+1\), \(\beta=-\E[X_\alpha u(X_\alpha)^2]>0\). Then
\[
\mathcal D_\alpha(r)=\frac{n}{n-1}\frac{\beta}{n!}r^n+O(r^{n+1}).
\]
The remainder is uniform on compact subsets of a strict region with this \(h\). For every fixed \(\alpha<1\) in the stated positive range some \(S_\ell\) has a negative direction. The order is locally constant where the first non-positive-definite matrix fails strictly, and diverges as \(\alpha\uparrow1\) through these regions.
\end{theorem}

\section{Generating function and the quantum tail}
The state \((1-z)z^{\hat N}\), \(0\le z<1\), is thermal with covariance \((1+z)I_2/[2(1-z)]\). The centered Wigner overlap is \(\Tr(\rho_1\rho_2)=\det(V_1+V_2)^{-1/2}\); hence
\[
P_r(z)=\prod_{\pm}\big[1+(1-z)(\alpha r+(e^{\pm2r}-1)/2)\big]^{-1/2}.
\]
With \(a_\pm=\alpha+(e^{\pm2r}-1)/(2r)\) analytically continued at zero and \(X_r=a_+G_++a_-G_-\), this equals \(\E e^{-r(1-z)X_r}\) near \(z=0,1\). Here \(X_r\) can be negative and is not a classical optical intensity. Analyticity and all fixed polynomial weights are justified by a common exponential moment on small complex parameter neighborhoods. Extracting coefficients gives
\[
 j!p^{(r)}_j=r^j\E[X_r^j e^{-rX_r}],\qquad
 \E\hat N=r\E X_r=\alpha r+\sinh^2 r.
\]
Using the positive count generating series and increasing real \(z\) to 1 after differentiating gives
\(\E[(\hat N)_{n+1}]=r^{n+1}\E X_r^{n+1}=O(r^{n+1})\).
As \((j)_{n+1}\ge n!j\) for \(j\ge n+1\), the quantum mean tail is \(O(r^{n+1})\). We will not assume any such tail bound for arbitrary classical competitors.

\section{Positive quadrature at strict failure}
Write \(X=X_\alpha\). On polynomials of degree at most \(h-1\), \(\langle f,g\rangle_1=\E[X f(X)g(X)]\) is positive by \(S_h>0\). Define compressed multiplication by \(\langle f,Jg\rangle_1=\E[X^2 f(X)g(X)]\); it is strictly positive because the real-line law has full support. Also \(J^j1=x^j\) for \(j<h\); thus \(1\) is cyclic, the \(h\) eigenvalues \(x_i\) of \(J\) are distinct and positive, and the spectral weights \(b_i=\|\Pi_i1\|_1^2\) are positive. The shifted-orthogonal polynomial \(u\) is the characteristic polynomial, since \(Jx^{h-1}\) is the shifted projection of \(x^h\) and \(u(J)1=0\).
For \(\deg P\le 2h-1\), divide \(P\) by \(u\). The quotient term vanishes under the shifted expectation and at the roots. For the remainder use the spectral expansion of \(\langle1,P(J)1\rangle_1\). This proves \(\E[XP(X)]=\sum_i b_iP(x_i)\).

Give the node \(x_i\) weight \(w_i=b_i/x_i\) and the zero node weight \(w_0=1-\sum_iw_i\). This measure matches \(m_0,\ldots,m_{2h}\). Its exactness on the square \((u(x)/u(0))^2\) gives \(w_0=\E[(u(X)/u(0))^2]>0\), This proves positivity of the weights directly. The polynomial \(B(x)=xu(x)^2\) is nonnegative for \(x\ge0\), monic of degree \(n\), and vanishes on these nodes. Hence this quadrature has \(n\)th-moment excess \(\beta\) over \(m_n\), minimally among nonnegative measures matching the moments through \(n-1\). The Schur complement is \(-\beta\).

\section{Lower bound against arbitrary classical tails}
Define \(H_r(j)=j!r^{n-j}[x^j]B(x)\) for \(j\le n\), and zero beyond. Every mixed Poisson law satisfies
\(\E_c H_r=r^n\int e^{-I}B(I/r)\,d\mu\ge0\); heavy intensity tails do not affect this bounded witness. The quantum expectation is \(-\beta r^n+O(r^{n+1})\). Let \(\Delta_j=c_j-p_j^{(r)}\) and \(T=\TV(p^{(r)},c)\). Since \(H_r(n)=n!\) and earlier entries are \(O(r)\),
\[
n!\Delta_n+O(r)T\ \ge \beta r^n-O(r^{n+1}).
\]
The \(O(r)T\) term can be chosen nonnegative and uniformly in the competitor. Equality of the finite means and \(\sum\Delta_j^- =T\) imply
\[
 n\Delta_n^+\le\sum_j j\Delta_j^+
 =\sum_j j\Delta_j^-\le (n-1)T+n\Delta_n^-+\sum_{j\ge n+1}j p_j^{(r)} .
\]
Only the negative difference in the high-count tail enters. Therefore \(n\Delta_n\le(n-1)T+O(r^{n+1})\), which proves the lower coefficient of Theorem~\ref{main}.

\section{Matching physical mixture}
Use the positive quadrature as initial data for a measure \(\sigma_r\), with all masses and positive nodes allowed to vary while leaving the zero node fixed. Match expectations for the functions
\[
1,\quad x,\quad x^j e^{-rx}\ (2\le j\le n-2),\qquad
\phi_r(x)=(n-2)x^{n-1}\int_0^1 s^{n-3}e^{-rsx}\,ds
\]
to the corresponding expectations under \(X_r\). There are \(n\) equations and \(2h+1=n\) parameters. At zero these functions are the monomials of degree \(0,\ldots,n-1\). If the Jacobian had a nontrivial left null row, its associated polynomial of degree at most \(2h\) would vanish at zero and doubly at the \(h\) strictly positive nodes, impossible. Thus the analytic implicit function theorem yields positive smooth weights and bounded positive scaled nodes. It gives exact probability normalization and exact mean of intensity \(I=rx\), and exact counts \(2,\dots,n-2\). The identity
\[
\frac{r^{n-2}}{(n-2)!}\phi_r(x)
=x\left(1-e^{-rx}\sum_{j=0}^{n-3}\frac{(rx)^j}{j!}\right)
\]
then matches the count 1 as well (including when \(n=3\), when the middle range is empty). The identity holds on all real \(x\), including for the auxiliary quantum expectations.

The matching classical law has \(\Delta_n=\beta r^n/n!+O(r^{n+1})\), by the moment excess at \(r=0\). It has bounded scaled intensity, so its mean and probability tails above \(n\) are \(O(r^{n+1})\); the quantum obeys the same by the factorial moment estimate above. Exact matching and conservation of total mass and mean yield \(\Delta_{n-1}=-n\Delta_n/(n-1)+O(r^{n+1})\) and \(\Delta_0=\Delta_n/(n-1)+O(r^{n+1})\). The positive leading entries are \(0,n\), so its TV reaches the lower coefficient. On a compact subset of one strict region, ordered nodes and weights depend continuously on \(\alpha\), are separated and bounded away from zero, and the Jacobian inverses and local exponential moments are bounded. A finite cover of parameter-dependent implicit-function neighborhoods gives a common \(r\)-window and uniform remainders.

\section{Finite hierarchy and numerical-free examples}
The real-line law \(P_\alpha\) of \(X_\alpha\) has an exponential moment and a genuine negative part of its support when \(0<\alpha<1\). Polynomials are dense in \(L^2(|x|\,dP_\alpha)\): an orthogonal function would define a finite signed measure with an exponential moment by Cauchy--Schwarz, whose Fourier transform is analytic in a strip with all derivatives zero at the origin. Uniqueness implies the orthogonal function vanishes. Approximate the negative-axis indicator in that norm; its shifted quadratic value is strictly negative, and approximation preserves the sign eventually by Cauchy--Schwarz on the difference of squares. A finite shifted matrix must therefore fail positivity. All its determinants are polynomial in \(\alpha\) and strictly positive at \(\alpha=1\), where \(X_1=2G_+\). Thus the exceptional determinant zeros are countable; where the first failure is strict the index is locally constant and it eventually exceeds any fixed index along strict \(\alpha\uparrow1\).

Differentiating the generating function \((1-2\alpha t+(\alpha^2-1)t^2)^{-1/2}\) gives
\(m_{j+1}=\alpha(2j+1)m_j+(1-\alpha^2)j^2m_{j-1}\), starting with \(m_0=1,m_1=\alpha\). The first three shifted determinants are
\[
 \alpha,\qquad 2\alpha^4+5\alpha^2-1,\qquad
 12\alpha(2\alpha^8+21\alpha^6+30\alpha^4+19\alpha^2-12).
\]
A negative second determinant gives a cubic regime with \(\beta=(1-5\alpha^2-2\alpha^4)/\alpha\) and coefficient \(\beta/4\). At \(\alpha=1/2\), \(h=2\), \(u=x^2-17x+81/2\), and \(\beta=645/8\); the nonzero nodes are \((17\pm\sqrt{127})/2\), giving the illustrative distance \(215r^5/256+O(r^6)\).

\section{The first singular window}\label{sec:crossover}
The first shifted determinant after $m_1$ vanishes at $u_*=(\sqrt{33}-5)/4$, $\alpha_*=\sqrt{u_*}$. Freeze $\alpha=\alpha_*+sr$. Use unlabelled moments at $\alpha_*$ and put
\[
\begin{gathered} b=m_2/m_1,\quad w=m_1/b,\quad C=12u_*(4+u_*),\\
 V=2\sqrt{33},\qquad D=C/24,\quad a(s)=[C-V(s+1)]/6. \end{gathered}
\]
Let $q_j(y)=e^{-y}y^j/j!$ for physical intensity $y>0$, and let $\lambda\ge0$, $\eta\ge0$ with
\[
 \int_{(0,1]}y^3\,d\eta+\int_{(1,\infty)}y\,d\eta<\infty.
\]
Write
\begin{align*}
 z_3&=a+\lambda+\int q_3\,d\eta,&
 z_4&=-D+\int q_4\,d\eta,&
 z_j&=\int q_j\,d\eta\ (j\ge5),\\
 S&=\sum_{j\ge3}z_j,& H&=\sum_{j\ge3}jz_j .
\end{align*}
\begin{theorem}
Uniformly for $s$ on every compact interval,
\[
 r^{-4}\mathcal D_{\alpha_*+sr}(r)\longrightarrow L(a(s)),\qquad
 L(a)=\inf_{\lambda,\eta}\frac{\sum_{j\ge3}|z_j|+|S|+(H-\max(0,2S))_+}{2}.
\]
For the infimum at most four atoms in $\eta$ suffice. The coefficient is positive and locally bounded away from zero. It equals $a$ for $D\le a\le2D$ and $3a/2-D$ for $a\ge2D$. For $a<D$, $0<L(a)<D$, and $L(a)\to0$ as $a\to-\infty$.
\end{theorem}
\begin{proof}
\emph{Expansion and baseline.}
The first four moments are $\alpha,1+2\alpha^2,\alpha(9+6\alpha^2),9+72\alpha^2+24\alpha^4$. Thus $m_1m_3-m_2^2=2\alpha^4+5\alpha^2-1$. At its positive root $(1-w)\delta_0+w\delta_b$ matches moments through degree three, $0<w<1$, and $b^2=9+6u_*$. For $P(x)=x(x-b)^2$, $\E P(X)=0$ and $\E[XP(X)]=m_4-b^2m_2=C$. The derivative of $\E P(X_\alpha)$ is $V$ at $\alpha_*$: one may vary $b$ as $m_2/m_1$ since the partial derivative with respect to $b$ there is zero, reducing to the derivative of $(2\alpha^4+5\alpha^2-1)/\alpha$. The scaled auxiliary variable in the generating function satisfies $X_r=X+r(s+1)(G_++G_-)+O(r^2)(G_++G_-)$, for the unit-scale shape-half Gamma variables $G_\pm$. Uniform exponential moments give
\begin{equation}\label{eq:critw}
6p_3-4rbp_2+r^2b^2 p_1
=r^3\E[e^{-rX_r}P(X_r)]=r^4[V(s+1)-C]+O(r^5).
\end{equation}
Also $p_4/r^4\to m_4/24$ and $\sum_{j\ge k}jp_j=O(r^k)$ for fixed $k\ge1$, by the positive quantum factorial moments. The classical counterpart of \eqref{eq:critw} is the expectation of $W_r(y)=e^{-y}y(y-rb)^2\ge0$.

Fit the two weights at $0,rb_r$ and the scaled node $b_r$ to normalization, exact scaled mean, and $2c_2/r^2=2p_2/r^2$. The tests in scaled intensity $x=y/r$ are $1,x,x^2e^{-rx}$, with Jacobian of magnitude $wb^2$ at $r=0$. The implicit function theorem keeps weights positive and gives $b_r=b+O(r)$ uniformly for bounded $s$. The witness is $O(r^5)$. Both weighted count tails from $j=3$ are $O(r^3)$, hence mean matching gives $c_1-p_1=O(r^3)$. The witness now gives $c_3-p_3=O(r^4)$. The weighted tails from $j=4$ are $O(r^4)$, and exact mass and mean give the full TV bound $O(r^4)$.

\emph{Lower bound.}
Take near minimizers along any $r\downarrow0$, $s\to s_0$ in a compact interval and set $z_j^{(r)}=(c_j-p_j)/r^4$. Exact mean and the first four cells give $\sum_{j\ge4}j c_j=O(r^4)$, and the witness expectation is $O(r^4)$. The laws $r^{-4}\mu$ of unscaled intensity, with this prefactor, are locally bounded on $(0,\infty)$: the sum $\sum_{j\ge4}j q_j(y)=y[1-e^{-y}(1+y+y^2/2)]$ is positive there, and bounds $\int_{[1,\infty)} y\,d\mu$ by $O(r^4)$. Take a vague limit $\eta$. Locally uniformly $W_r\to6q_3$, so positivity gives $\liminf r^{-4}\int W_r d\mu\ge6\int q_3 d\eta$. Fatou for the remaining cells proves the stated integrability condition since $\sum_{j\ge3} j q_j(y)=y[1-e^{-y}(1+y)]$ is comparable to $y^3$ near zero and $y$ at infinity.

The laws at $x=y/r$ are tight by first moments. Their limiting support lies in $\{0,b\}$ since $r^{-3}\int W_r\,d\mu=O(r)$. On $2rb<y\le1$, $W_r(y)\ge e^{-1}y^3/4$ and $y/r\le y^3/(4r^3b^2)$, so the scaled first moment there is $O(r)$; above $1$ it is $O(r^3)$. Thus the limiting weight at $b$ is $w$. For fixed $j\ge4$, split at $2rb,\delta,K$ with $0<\delta<1<K$. The weak scaled law gives $wb^4/24$ for $j=4$ and zero for higher cells below $2rb$, after division by $r^4$. On $(2rb,\delta]$, $q_4\le yW_r/6$ and $q_j/q_4=4!y^{j-4}/j!$. This contribution vanishes as $\delta\downarrow0$. On $[\delta,K]$ use vague convergence with atom-free endpoints, and above $K$ use the bounded scaled mean and $\sup_{y\ge K}q_j(y)/y\to0$. This gives the asserted limits at $j\ge4$, since $wb^4-m_4=-C$. At cell three the witness forces $z_3=a+\lambda+\int q_3d\eta$ for $\lambda\ge0$, because the bounded low-cell scaled differences multiplied by $r$ or $r^2$ vanish.

Unweighted count tails are tight from the weighted bound, so limiting mass is zero. First moment may escape by $M\ge0$: the negative weighted tail above count four is bounded by the $O(r^5)$ quantum tail. Thus $z_0+z_1+z_2=-S$ and $z_1+2z_2=-H-M$. Transferring half of $z_1$ to each endpoint keeps both constraints and cannot increase the absolute sum. At $x=H+M$ the minimized low-cell norm is $|-S+x/2|+|x/2|$. Minimization over $x\ge H$ gives $|S|+(H-\max(0,2S))_+$. This proves the lower bound without a classical higher-moment restriction.

\emph{Recovery and uniformity.}
Truncate $\eta$ to compact positive intervals and approximate by finite atomic measures: $y\mapsto(q_j(y))_{j\ge3}$ is continuous there in $\sum j|z_j|$ by uniform Poisson tails, and the stated integrability controls the truncation. The objective uses only four integrals, of $q_3,q_4,\sum_{j\ge5}q_j,\sum_{j\ge5}j q_j$. Any finite positive combination compresses to at most four atoms by linear dependence of these four-vectors, eliminating one weight at a time without losing nonnegativity.

Fix such an $\eta=\sum t_i\delta_{y_i}$, $\lambda$, and minimizing $M$. Put probability $r^4t_i$ at $y_i$, probability $6\lambda r/P(x_0)$ at fixed scaled intensity $rx_0$, $x_0>0$, $x_0\ne b$, and probability $Mr^5$ at $1/r$. The scaled atom supplies witness $6\lambda r^4+o(r^4)$ and negligible high-count contribution; the escaping atom carries mean $Mr^4$ but negligible scaled TV and witness. Fit the same two main atoms, enforcing exact mass, mean and $c_2=p_2-r^4(H+M)/2$. The scaled targets differ by $O(r)$ after subtracting the known atoms, so positivity, $b_r=b+O(r)$ and the main witness $O(r^5)$ persist. Bounded scaled nodes give the stated fourth-cell limit and negligible higher weighted tails. The fixed physical atoms give their stated Poisson contributions including the weighted tails. The witness fixes $z_3$, then exact mass and mean give $z_1=0$, $z_0=-S+(H+M)/2$. Thus these physical competitors attain the limiting cost. A change $da$ at cell three is balanced by $-3da/2$ at cell two and $da/2$ at cell zero, showing that $L$ is $3/2$-Lipschitz. Apply the lower proof and a fixed near-optimal recovery at $s_0$ along every sequence $s\to s_0$ in a compact interval. This proves uniformity.

\emph{Positivity and branches.}
For limiting cost $T$ every $|z_j|\le T$ since the signed mass is zero. For $0<\delta\le1$, use $q_4\le\delta q_3/4$ below $\delta$ and $q_5\ge\delta q_4/5$ above it:
\[
 D\le T+\tfrac{\delta}{4}(T+|a|)+5T/\delta .
\]
For $|a|\le A$ take $\delta=\min(1,2D/(1+A))$, which gives \(T\ge D/[2(1+\delta/4+5/\delta)]\). If $D\le a\le2D$, $z_3\ge a$ and the baseline $\lambda=\eta=0$ reaches $a$. If $a\ge2D$, $H\ge0$; low cells carry negative mass at least $H/2$, and cell four can add $(-z_4)_+$. Thus $T\ge H/2+(-z_4)_+$, nondecreasing in each high cell, with minimum $3a/2-D$ reached by the baseline. If $a<D$, first take $\eta=0$ and $\lambda=(-a)_+$, so $S,H,z_4$ are strictly negative. Add a small positive fixed-intensity atom preserving those signs: then $T=-z_4<D$. For large negative $a$, an atom of mass $D/q_4(y)$ at $y=4D/(-a)$ with $\lambda=0$ cancels cells three and four and leaves weighted tail $O(Dy)$. This is a limit of $L$ only, not a uniform expansion at unbounded $s$.
\end{proof}

\section{Scope and prior results}
Phase-insensitive nonclassicality of heated squeezed vacuum is established \cite{ams,kly}. The positive mixed-Poisson moment representation and shifted arrays are treated in Ref.~\cite[Secs.~III--IV]{sim}; the use of distance to the full classical state set is also established \cite{hill,nair}. Recent work derives classicality tests from a finite set of count probabilities \cite{innocenti} and supporting inequalities for the convex set of photocount statistics \cite{kovtoniuk}. Those tests constrain the observed probabilities without prescribing the competitor mean. Here the exact mean enters both the lower bound and the construction of the minimizing asymptotics. Our results concern the sharp optimized distance in an \emph{exact-mean} slice: the strict coefficient hierarchy and the first singular window, where the near-zero intensity defect and finite-intensity tails must both be permitted. We do not classify higher singular thresholds, cover unbounded \(s=s(r)\), or infer performance under mean miscalibration, finite samples, or experimental noise calibration.

\section*{Declarations}
\textbf{Funding.} This research received no external funding.\par
\textbf{Data availability.} All results are analytical. No datasets were generated or analysed. The supplementary code verifies algebraic identities in the examples.\par
\textbf{AI assistance.} The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.\par
\textbf{Conflicts of Interest.} The author declares no conflicts of interest.

\end{document}